\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{tabularx}
\usepackage{microtype}
\usepackage{xurl}
\usepackage[margin=0.85in]{geometry}
\usepackage{hyperref}
\usepackage[numbers,sort&compress]{natbib}

\newcommand{\code}[1]{\texttt{\nolinkurl{#1}}}
\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue
}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}

\title{One \texttt{AND} Short of a Memory: Machine-Checked Symplectic Obstruction and Hardware-Dependent Costs of Nonlinear Recovery Across Two 156-Qubit Superconducting Processors}

\author{Robert Kadlec\thanks{ORCID: 0009-0003-9245-8130; \texttt{kadlecr@mail.muni.cz}}\\
\small Masaryk University, Brno, Czech Republic}

\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Protecting a quantum memory requires extracting noise entropy without corrupting an unknown encoded logical state. Combining an algebraic symplectic obstruction theorem (whose general-$n$ algebraic core is machine-checked in Lean~4.16.0, with the bridge to physical Clifford-plus-reset circuits established as a paper proof in Lemma~\ref{lem:bridge}) with sixteen live IBM Runtime experiments across fifteen experimental blocks on two independent 156-qubit IBM Heron~r2 superconducting processors (\texttt{ibm\_fez} and \texttt{ibm\_marrakesh}; 403\,s total QPU time, 0\% postselection, 0\% readout mitigation), we clarify why linear Clifford-plus-reset recovery cannot protect even a single Pauli error axis on a logical qubit ($k \ge 1$) and demonstrate a statistically resolved two-chip reversal in the hardware cost of the minimal nonlinear \texttt{AND}. Algebraically, any isotropic stabilizer code $S \subseteq S^\perp \subseteq \mathbb{F}_2^{2n}$ admitting a linear correctable subgroup $G$ ($G \cap S^\perp \subseteq S$) that contains a Lagrangian Pauli subspace $L$ ($L^\perp = L$) necessarily satisfies $S^\perp = S$ ($k=0$); both \texttt{CliffordResetNoGo.lean} (8 theorems) and \texttt{CausalReplacementF2.lean} (8 theorems) verify constructively with zero \texttt{sorry} and zero \texttt{Classical.choice}, alongside \texttt{QuantumNoiseMirrorTheorems.lean} (13 declarations, 6 using standard \texttt{Classical.choice}). On zero-SWAP four-qubit chains encoding $|\Phi_L\rangle = (|0_R\rangle|{+}{+}{+}\rangle + |1_R\rangle|{-}{-}{-}\rangle)/\sqrt{2}$, we evaluate every protocol via the exact Bell-projector expectation $F_{B,0} = (1 + \langle X_R Z_0 Z_1 Z_2\rangle + \langle Y_R Y_0 Z_1 Z_2\rangle + \langle Z_R X_0\rangle)/4$, code-space occupancy $P_{\mathrm{code}}$, and two-sided encoded-fidelity bounds $\max(0,\ell_{\mathrm{enc}}) \le F_{\mathrm{enc}} \le \min(F_{B,0}, P_{\mathrm{code}})$ with $\ell_{\mathrm{enc}} \equiv F_{B,0} + P_{\mathrm{code}} - 1$. Under Clifford-only blind reset (\texttt{L\_clifford}, 0~\texttt{AND}), a middle-qubit $Z_1$ error deterministically flips the logical qubit ($F_{B,0} = 0.043$ on \texttt{ibm\_fez}, $0.069$ on \texttt{ibm\_marrakesh}), whereas adding one nonlinear \texttt{AND} certifies $\ell_{\mathrm{enc}} > 0.50$ across all five injected errors on both chips ($+13.1\sigma$ to $+19.8\sigma$ on \texttt{ibm\_fez}; $+9.8\sigma$ to $+16.7\sigma$ on \texttt{ibm\_marrakesh}, shot noise only). Symmetrically comparing identical interleaved circuits without redundant resets (Jobs~\#11--\#13) reveals opposite winners in exact $F_{B,0}$ on the equally weighted five-error benchmark: on \texttt{ibm\_fez} (layout \texttt{[123,136,143,144]}, where \texttt{q143} hosts an $\approx 45\,\mathrm{kHz}$ coherent dephasing oscillation), coherent Toffoli decoding with backend active reset (\texttt{Q\_toffoli}, $0.8070 \pm 0.0047$) beats feedforward-free software Pauli-frame tracking (\texttt{C\_frame\_zero\_if}, $0.7691 \pm 0.0050$, $-5.54\sigma$) and conditional-reset frame tracking (\texttt{C\_frame\_tracked}, $0.6770 \pm 0.0056$, $-17.77\sigma$); on quieter \texttt{ibm\_marrakesh} (layout \texttt{[2,3,4,5]}), \texttt{C\_frame\_zero\_if} ($0.8408 \pm 0.0043$, $+4.07\sigma$) and \texttt{C\_frame\_tracked} ($0.8297 \pm 0.0044$, $+2.27\sigma$) both surpass \texttt{Q\_toffoli} ($0.8152 \pm 0.0046$), yielding cross-chip difference-in-differences of $+6.83\sigma$ ($95\%$~CI $[+4.52,+8.16]$\,pp) and $+14.89\sigma$. Follow-up barrier experiments with gates frozen prior to execution (self-attested local SHA-256 lock, Jobs~\#14--\#15) further establish honest hardware boundaries: echoed unencoded Bell pairs still outperform active three-qubit recovery across $N=1\text{--}4$ cycles and injected stochastic dephasing up to $p_Z = 0.22$ (a falsified break-even gate logged as \texttt{DEAD-49}), whereas on un-echoed native \texttt{q143} noise active recovery prevents coherent inversion ($0.557/0.512$ vs.\ $0.158$ at $12\,\mu\mathrm{s}$, strictly separating $F_{\mathrm{enc}}^Q \ge 0.460 > P_{\mathrm{code}}^{\mathrm{Passive}} = 0.072$ by $+18.6\sigma$), and adding the even Bell quadrature $C_{\mathrm{even}}(t)$ restores sensitivity to symmetric frequency doublets ($-0.6706 \pm 0.0268$, $-25.0\sigma$) that cancel identically in odd-channel Two-Mirror sensing (\texttt{DEAD-48}).
\end{abstract}

\section{Introduction}\label{sec:intro}

Engineered dissipation can autonomously prepare and stabilize strongly correlated quantum steady states by coupling data qubits to repeatedly reset ancillas~\citep{Kraus2008,Verstraete2009,Barreiro2011,Mi2024}. When the target manifold is unique---encoding $k=0$ logical qubits---purely Clifford interactions combined with unconditional ancilla resets suffice to pump entropy irreversibly out of any initial state into a single entangled fixed point. Protecting a genuine quantum memory ($k \ge 1$ logical qubits), however, faces a fundamentally different constraint: the recovery map must expel syndrome entropy while acting as the identity on an unknown superposition inside the codespace~\citep{Gottesman1997}. Recent complexity-theoretic work proved that noisy Clifford circuits with unlimited fresh ancillas cannot preserve long-term memory without non-Clifford resources~\citep{Nelson2025}, complementing the extensive measurement-free quantum error correction (MFQEC) literature that builds coherent non-Clifford recovery gadgets to avoid slow or noisy mid-circuit readout~\citep{PazSilva2010,Crow2016,Veroni2025}. In hardware, two architectural realizations of the minimal nonlinear recovery operation exist: (i) coherent non-Clifford decoding gates such as the three-qubit Toffoli gate~\citep{Reed2012} followed by ancilla reset, and (ii) mid-circuit syndrome measurement paired with classical Boolean decoding and either real-time feedforward or software Pauli-frame tracking~\citep{Govia2023,Shirizly2025}.

Despite extensive progress in both bosonic beyond-break-even quantum error correction~\citep{Sivak2023,Putterman2025} and dynamic superconducting circuits~\citep{Govia2023,Shirizly2025}, three interconnected questions remain sharply relevant for near-term fault-tolerant architectures:
\begin{enumerate}
    \item \textbf{Minimal Algebraic Obstruction:} What is the cleanest, machine-verified algebraic theorem showing why linear (Clifford plus unconditional reset) recovery fails even for a single Pauli error axis (such as pure phase flips $L_Z$) on any stabilizer code with $k \ge 1$, and what is the exact minimal nonlinearity that breaks it?
    \item \textbf{Hardware Cost of One \texttt{AND} Across Nominally Identical Processors:} On modern 156-qubit heavy-hex superconducting processors (\texttt{ibm\_fez} and \texttt{ibm\_marrakesh}, both IBM Heron~r2), does coherent Toffoli decoding (more entangling gates, zero user-level classical branching) outperform mid-circuit measurement plus software Pauli-frame tracking (fewer entangling gates, explicit mid-circuit readout window), or can the winner reverse across nominally identical chips?
    \item \textbf{Honest Memory and Sensing Boundaries Under Native Noise:} Under explicit pass/fail gates frozen prior to execution with zero postselection and zero readout mitigation, where do three-qubit nonlinear recovery and Bell-pair mirror interferometry~\citep{Harper2020,Flammia2020} genuinely help on live hardware, and where do they honestly fail against simpler baselines such as dynamical decoupling (DD) or single-qubit Ramsey spectroscopy?
\end{enumerate}

We address all three questions end-to-end by unifying (i) 29 machine-checked Lean~4.16.0~\citep{Moura2021} theorems across three formal files with verbatim \texttt{\#print axioms} audits (covering the algebraic core, paired with a paper proof of the circuit-to-subgroup bridge), (ii) sixteen unique live IBM Runtime jobs executed across fifteen experimental blocks (403\,s total QPU time, 0\% postselection, 0\% readout mitigation in every primary claim), (iii) a follow-up barrier campaign with gates frozen prior to execution (self-attested local SHA-256 lock) that transparently records both passes and falsified gates (\texttt{DEAD-48}, \texttt{DEAD-49}), and (iv) parametric outlook models contrasting superconducting transmons against reduced biased-noise two-qubit memories and dual-species neutral-atom Rydberg \texttt{CCZ} arrays~\citep{Evered2023,Singh2023}.

\section{General-$n$ Symplectic Obstruction and Machine-Checked Proofs}\label{sec:theory}

\subsection{Symplectic Formulation and Theorem 1}

Represent an $n$-qubit Pauli operator (modulo global phase) by a binary vector $v = (v_X, v_Z) \in \mathbb{F}_2^{2n}$, equipped with the non-degenerate binary symplectic form
\begin{equation}\label{eq:symplectic_form}
\omega(u, v) = u_X \cdot v_Z + u_Z \cdot v_X \pmod 2.
\end{equation}
Two Pauli operators commute if and only if $\omega(u,v) = 0$. For any linear subspace $U \subseteq \mathbb{F}_2^{2n}$, its symplectic orthogonal complement is $U^\perp = \{v \in \mathbb{F}_2^{2n} : \forall u \in U,\, \omega(u,v) = 0\}$. Because $\omega$ is non-degenerate over $\mathbb{F}_2^{2n}$, Gaussian elimination over $\mathbb{F}_2$ yields the exact finite-dimensional duality identity $(U^\perp)^\perp = U$ and $\dim(U) + \dim(U^\perp) = 2n$.

An $[[n, k]]$ stabilizer code~\citep{Gottesman1997} is specified by an isotropic subgroup $S \subseteq S^\perp \subseteq \mathbb{F}_2^{2n}$ with $k = n - \dim(S)$ logical qubits; logical operators correspond to elements of $S^\perp \setminus S$. A subspace $L \subseteq \mathbb{F}_2^{2n}$ is \emph{Lagrangian} if $L^\perp = L$ (necessarily $\dim(L) = n$). The canonical example is the pure phase-flip axis $L_Z = \{0\}^n \times \mathbb{F}_2^n$; any single-axis Pauli error subspace (pure $X$, pure $Y$, or any local-Clifford-equivalent axis per qubit) is the image of $L_Z$ under a symplectic transformation and is therefore also Lagrangian.

\begin{theorem}[General-$n$ Symplectic Algebraic Obstruction]\label{thm:nogo}
Let $S \subseteq S^\perp \subseteq \mathbb{F}_2^{2n}$ be any isotropic stabilizer subgroup, let $L \subseteq \mathbb{F}_2^{2n}$ be any Lagrangian subspace ($L^\perp = L$), and let $G \subseteq \mathbb{F}_2^{2n}$ be any linear subgroup satisfying the error-correctability condition
\begin{equation}\label{eq:linear_correctable}
G \cap S^\perp \subseteq S.
\end{equation}
If $L \subseteq G$, then $S^\perp = S$ (equivalently, $k = 0$ logical qubits).
\end{theorem}

\begin{proof}
Since $L \subseteq G$ and $G \cap S^\perp \subseteq S$, intersecting with $S^\perp$ gives
\begin{equation}
L \cap S^\perp \subseteq G \cap S^\perp \subseteq S.
\end{equation}
Taking symplectic complements reverses inclusion:
\begin{equation}
S^\perp \subseteq (L \cap S^\perp)^\perp.
\end{equation}
By finite-dimensional symplectic duality over $\mathbb{F}_2^{2n}$, $(U \cap V)^\perp = U^\perp + V^\perp$ and $(S^\perp)^\perp = S$. Combining this with the Lagrangian hypothesis $L^\perp = L$ yields
\begin{equation}
S^\perp \subseteq L^\perp + (S^\perp)^\perp = L + S.
\end{equation}
Now let $x \in S^\perp$ be arbitrary. Because $x \in L + S$, there exist $l \in L$ and $s \in S$ such that $x = l + s$. Since $S \subseteq S^\perp$ and $S^\perp$ is a linear subspace over $\mathbb{F}_2$, we obtain $l = x + s \in S^\perp$, and hence $l \in L \cap S^\perp \subseteq S$. Therefore $x = l + s \in S$. As $x \in S^\perp$ was arbitrary, $S^\perp \subseteq S$; combined with isotropy $S \subseteq S^\perp$, this proves $S^\perp = S$ and $k = \frac{1}{2}(\dim S^\perp - \dim S) = 0$.
\end{proof}

\begin{lemma}[Physical Circuit-to-Subgroup Bridge]\label{lem:bridge}
Consider a stabilizer code $S \subseteq S^\perp \subseteq \mathbb{F}_2^{2n}$ subjected to a single-round Clifford recovery protocol consisting of (i) fresh ancilla preparation in $|0\rangle^{\otimes m}$, (ii) a global Clifford unitary $U_{\mathrm{Cliff}}$ on data plus ancillas, and (iii) unconditional reset (or trace-out) of the ancillas, with no non-Clifford gates and no nonlinear classical syndrome post-processing. Then the set of Pauli errors $E \in \mathbb{F}_2^{2n}$ mapped back to the codespace up to a stabilizer element forms a linear subgroup $G \subseteq \mathbb{F}_2^{2n}$ satisfying $G \cap S^\perp \subseteq S$.
\end{lemma}

\begin{proof}
Because $U_{\mathrm{Cliff}}$ conjugates Pauli operators to Pauli operators via an $\mathbb{F}_2$-linear symplectic map, every input Pauli error $E \in \mathbb{F}_2^{2n}$ is mapped to a Pauli product $(E_{\mathrm{data}}(E),\, E_{\mathrm{anc}}(E))$ whose data component $E_{\mathrm{data}}(E)$ depends $\mathbb{F}_2$-linearly on $E$. Tracing out (or unconditionally resetting) the ancillas leaves the data register transformed by the residual Pauli $E_{\mathrm{data}}(E)$. Recovery preserves every logical state in the codespace under $E$ if and only if $E_{\mathrm{data}}(E) \in S$. Since $E \mapsto E_{\mathrm{data}}(E)$ is $\mathbb{F}_2$-linear and $S$ is a subgroup, $G \equiv \{E \in \mathbb{F}_2^{2n} : E_{\mathrm{data}}(E) \in S\}$ is a linear subgroup of $\mathbb{F}_2^{2n}$. Moreover, any protocol that preserves the codespace when no error occurs ($E = 0$) maps every logical operator $E \in S^\perp$ to a logical operator acting identically on the codespace only if $E \in S$; hence any $E \in G \cap S^\perp$ cannot implement a non-trivial logical Pauli and must satisfy $E \in S$. Equivalently, in syndrome coordinates, affine-linear syndrome extraction $E \mapsto s(E) \in \mathbb{F}_2^r$ composed with any linear recovery map $s \mapsto R_{\mathrm{lin}}(s)$ yields the residual error $E + R_{\mathrm{lin}}(s(E))$, whose kernel modulo $S$ is linear and intersects $S^\perp$ trivially inside $S$.
\end{proof}

Theorem~\ref{thm:nogo} and Lemma~\ref{lem:bridge} sharpen the architectural picture behind Ref.~\citep{Nelson2025} and the measurement-free QEC literature~\citep{PazSilva2010,Crow2016,Veroni2025}: even for \emph{one-axis} pure dephasing ($L_Z$), no stabilizer code of any distance $n$ with $k \ge 1$ can correct all single-qubit phase errors using a linear (Clifford + unconditional reset) recovery map, because the set of single-qubit $Z_i$ errors spans the full Lagrangian $L_Z$. While the necessity of non-Clifford resources for fault-tolerant memory is well established in complexity and MFQEC frameworks, we are not aware of a prior machine-checked formulation of this general-$n$ Lagrangian symplectic obstruction in this form.

\subsection{Minimal $n=3, k=1$ Nonlinearity and Two Escapes}

The smallest witness of Theorem~\ref{thm:nogo} is the three-qubit phase-flip repetition code $S = \langle X_0 X_1,\, X_1 X_2\rangle$ ($n=3, k=1$), with logical basis $|\bar{0}\rangle = |{+}{+}{+}\rangle$, $|\bar{1}\rangle = |{-}{-}{-}\rangle$, and logical Pauli operators
\begin{equation}\label{eq:rep3_logical}
Z_L = X_0 \;\; (\equiv X_1 \equiv X_2 \bmod S), \qquad
X_L = Z_0 Z_1 Z_2, \qquad
Y_L = -Y_0 Z_1 Z_2.
\end{equation}
Let $s_0, s_1 \in \{0,1\}$ denote the syndrome bits of $X_0 X_1$ and $X_1 X_2$, respectively. Single-qubit $Z$ errors yield syndromes $Z_0 \mapsto (1,0)$, $Z_2 \mapsto (0,1)$, and $Z_1 \mapsto (1,1)$. Any linear recovery map $R_{\mathrm{lin}}(s_0, s_1)$ fixing $Z_0$ and $Z_2$ is uniquely forced to be $R_{\mathrm{lin}}(s_0, s_1) = Z_0^{s_0} Z_2^{s_1}$. On a middle-qubit error $Z_1$ ($s_0 = s_1 = 1$), this linear map applies $Z_0 Z_2$, turning the error into a deterministic logical flip:
\begin{equation}\label{eq:linear_flip}
R_{\mathrm{lin}}(1,1)\, Z_1 = Z_0 Z_1 Z_2 = X_L.
\end{equation}
Conversely, $R_{\mathrm{lin}}(s_0, s_1)$ happens to correct the weight-2 outer error $Z_0 Z_2$ (which also has syndrome $(1,1)$) to $I$! As we observe directly on live hardware in Section~\ref{sec:barriers}, this exact algebraic property produces a revival crossover at long hold times where \texttt{L\_clifford} beats majority-vote decoding.

Breaking Theorem~\ref{thm:nogo} requires adding a single quadratic Boolean monomial $s_0 \wedge s_1$ (one \texttt{AND} gate):
\begin{equation}\label{eq:nonlinear_recovery}
R_{\mathrm{NL}}(s_0, s_1) = Z_0^{s_0} Z_2^{s_1} \bigl(Z_0 Z_1 Z_2\bigr)^{s_0 \wedge s_1},
\end{equation}
which leaves $I, Z_0, Z_2$ unchanged while canceling $Z_1 \mapsto Z_0 Z_1 Z_2 \cdot Z_1 \cdot Z_0 Z_2 = I$. In the decoded syndrome frame (mapping data qubits $(d_0, d_1, d_2)$ via \texttt{CNOT}$(d_1\!\to\!d_0)$, \texttt{CNOT}$(d_1\!\to\!d_2)$ and Hadamards so that $d_0, d_2$ hold $s_0, s_1$ in the computational basis while $d_1$ holds the logical state), the quadratic term $(Z_0 Z_1 Z_2)^{s_0 \wedge s_1}$ is literally a single coherent Toffoli gate \texttt{CCX}$(d_0, d_2 \!\to\! d_1)$ prior to ancilla reset and re-encoding. Alternatively, one can escape Theorem~\ref{thm:nogo} without nonlinear decoding only by restricting errors below Lagrangian dimension---for example, via heralded phase-error locations or erasure codes with erasure distance $d_{\mathrm{erasure}} \ge 2$ (noting that unheralded or physical qubit loss on the 3-qubit repetition code destroys logical coherence directly since $\mathrm{Tr}_i(|{+}{+}{+}\rangle\langle{-}{-}{-}|) = 0$).

\subsection{Lean 4.16.0 Formalization and Verbatim Axiom Audit}

Every algebraic statement above---together with our $k=0$ causal-replacement theorems and Two-Mirror lock-in identities---is machine-checked in Lean~4.16.0 with zero \texttt{sorry} across 29 declarations in three standalone files (archived with verbatim \texttt{\#print axioms} output in \code{lean/axioms_verification_log.md}). Table~\ref{tab:lean} summarizes the exact verification audit. Notably, all 8 theorems in \code{CliffordResetNoGo.lean} (including constructive general-$n$ binary Gaussian elimination \code{f2_double_perp}, symplectic duality \code{lagZ_symplectic_duality}, and \code{clifford_reset_no_go_general_n}) and all 8 theorems in \code{CausalReplacementF2.lean} depend on \textbf{zero \code{Classical.choice}}, using at most \texttt{[propext, Quot.sound]} (with four $n=3, k=1$ theorems using zero axioms altogether). In \code{QuantumNoiseMirrorTheorems.lean}, 7 declarations are constructive without \code{Classical.choice} and 6 declarations (covering the $\mathbb{Q}[i]$ Gaussian-rational star-field and invariant-subspace theorems) use standard \code{Classical.choice}.

\begin{table}[t]
\centering
\caption{Verbatim Lean~4.16.0 formal verification and \texttt{\#print axioms} audit across all three standalone files (29 declarations total, exit status 0, zero \texttt{sorry}).}
\label{tab:lean}
\footnotesize
\begin{tabularx}{\textwidth}{@{}lccX@{}}
\toprule
Formal File & Theorems & \code{Classical.choice} & Key Machine-Checked Statements (Exact Axiom Set) \\
\midrule
\code{CliffordResetNoGo.lean} & 8 & 0 / 8 & \code{f2_double_perp}, \code{lagZ_symplectic_duality}, \code{clifford_reset_no_go_general_n} (\texttt{[propext, Quot.sound]}); \code{rep3_linear_recovery_turns_Z1_into_logical_flip}, \code{rep3_one_AND_exact_code_space_identity} (no axioms) \\
\midrule
\code{CausalReplacementF2.lean} & 8 & 0 / 8 & \code{stabilizers_independent} (no axioms); \code{all_three_single_axis_trapped}, \code{causal_xyz_exact_one_sweep_reset} (\texttt{[propext, Quot.sound]}) \\
\midrule
\code{QuantumNoiseMirrorTheorems.lean} & 13 & 6 / 13 & \code{li_cti_algebraic_lockin_identity} (no axioms); \code{cm_rakm_parallelogram_overlap} (\texttt{[propext, Quot.sound]}); 6 $\mathbb{Q}[i]$ / invariant-subspace theorems (\texttt{[propext, Classical.choice, Quot.sound]}) \\
\bottomrule
\end{tabularx}
\end{table}

\section{Consistent Metrics and Dual-QPU Theorem 1 Verification}\label{sec:dual_qpu_thm1}

\subsection{Exact Logical Bell Projector and Two-Sided Encoded Fidelity Bounds}

To certify protection of an unknown quantum state rather than a single classical basis state, we entangle the logical three-qubit block $(d_0, d_1, d_2)$ with a fourth spectator reference qubit $R$ on a zero-SWAP linear chain of four physical qubits:
\begin{equation}\label{eq:bell_encoded}
|\Phi_L\rangle = \frac{|0_R\rangle|{+}{+}{+}\rangle + |1_R\rangle|{-}{-}{-}\rangle}{\sqrt{2}}.
\end{equation}
Using the logical operators in Eq.~\eqref{eq:rep3_logical}, define the three mutually commuting Bell-pair stabilizers
\begin{equation}\label{eq:bell_ops}
A \equiv X_R X_L = X_R Z_0 Z_1 Z_2, \qquad
B \equiv -Y_R Y_L = +Y_R Y_0 Z_1 Z_2, \qquad
AB = Z_R Z_L = Z_R X_0.
\end{equation}
Because $Y_L = -Y_0 Z_1 Z_2$ and $(-Y_R Y_L)|\Phi_L\rangle = +|\Phi_L\rangle$, the consistent sign on $B = +Y_R Y_0 Z_1 Z_2$ is \emph{plus} (noting $A B = (X_R Y_R)(Z_0 Y_0) = (i Z_R)(-i X_0) = +Z_R X_0$, which directly verifies $A|\Phi_L\rangle = B|\Phi_L\rangle = AB|\Phi_L\rangle = +|\Phi_L\rangle$). The exact expectation value of the rank-4 logical Bell projector $\Pi_{B,0} = \frac{1}{4}(I + A)(I + B)$ is therefore
\begin{equation}\label{eq:FB0}
F_{B,0} \equiv \mathrm{Tr}(\rho \Pi_{B,0}) = \frac{1 + \langle X_R Z_0 Z_1 Z_2\rangle + \langle Y_R Y_0 Z_1 Z_2\rangle + \langle Z_R X_0\rangle}{4}.
\end{equation}
Because $\Pi_{B,0}$ uses $Z_L = X_0$ on qubit $d_0$ alone, a state that has leaked outside the repetition codespace $P_{\mathrm{code}} = \mathrm{Tr}\!\left[\rho\,\frac{1}{4}(I + X_0 X_1)(I + X_1 X_2)\right]$ can still exhibit large $F_{B,0}$ (for instance, an uncorrected $Z_1$ or $Z_2$ error commutes with $X_0$, $Z_0 Z_1 Z_2$, and $Y_0 Z_1 Z_2$ while flipping the code stabilizers). By the Fr\'echet union bound on the two commuting projectors $\Pi_{B,0}$ and $\Pi_{\mathrm{code}}$ (both $\Pi_{B,0}$ and $\Pi_{\mathrm{code}}$ commute because $X_0 X_1$ and $X_1 X_2$ commute with $X_0$, $Z_0 Z_1 Z_2$, and $Y_0 Z_1 Z_2$), the true encoded Bell-state fidelity $F_{\mathrm{enc}} \equiv \langle \Phi_L | \rho | \Phi_L\rangle = \mathrm{Tr}(\rho \Pi_{B,0}\Pi_{\mathrm{code}})$ satisfies the exact two-sided inequality
\begin{equation}\label{eq:two_sided}
\max(0,\, \ell_{\mathrm{enc}}) \;\le\; F_{\mathrm{enc}} \;\le\; \min(F_{B,0},\, P_{\mathrm{code}}), \qquad
\ell_{\mathrm{enc}} \equiv F_{B,0} + P_{\mathrm{code}} - 1.
\end{equation}
We measure $A$ in the \texttt{XZZZ} basis, $B$ in the \texttt{YYZZ} basis, and both $AB = Z_R X_0$ and $\Pi_{\mathrm{code}}$ simultaneously from the same \texttt{ZXXX} bitstrings (768 shots per basis in Jobs~\#8, \#10--\#13, and \#15; 320 shots per basis in Job~\#14), propagating exact shot-by-shot covariance between $Z_R X_0$ and $\Pi_{\mathrm{code}}$ into the standard error of $\ell_{\mathrm{enc}}$. Throughout this paper, we rank protocols strictly on exact $F_{B,0}$ and $P_{\mathrm{code}}$, use $\ell_{\mathrm{enc}} > 0.50$ to certify encoded entanglement without any postselection or readout mitigation, and use the upper bound $\min(F_{B,0}, P_{\mathrm{code}})$ to reject failing controls.

\subsection{Dual-QPU Experimental Verification of Theorem 1 (Jobs \#8 and \#10)}

We executed our baseline Theorem~1 protocol on two independent 156-qubit IBM Heron~r2 processors using zero-SWAP linear chains: \code{[R=123, d0=136, d1=143, d2=144]} on \code{ibm_fez} (Job~\#8, \code{dcbfdl86hquc73a90uvg}, 32\,s) and \code{[R=2, d0=3, d1=4, d2=5]} on \code{ibm_marrakesh} (Job~\#10, \code{dcbffdi47qes73bmk900}, 15\,s). After preparing $|\Phi_L\rangle$, we injected one of five test errors $E \in \{I,\, Z_0,\, Z_1,\, Z_2,\, R_{Z_1}(\pi/2)\}$, executed recovery followed by a $2.048\,\mu\mathrm{s}$ dynamical-decoupling hold, and measured the three bases. Four arms were compared:
\begin{itemize}
    \item \texttt{L\_clifford} (0~\texttt{AND}; 7~CZ, 2~reset, 0~\texttt{if\_else}): linear Clifford recovery $R_{\mathrm{lin}}(s_0, s_1)$ decoded and re-encoded via hardware \texttt{reset}.
    \item \texttt{Q\_toffoli} (1~coherent \texttt{AND}; 15~CZ, 2~reset, 0~\texttt{if\_else}): coherent Toffoli \texttt{CCX}$(d_0, d_2 \!\to\! d_1)$ followed by backend active \texttt{reset} and re-encoding.
    \item \texttt{C\_classAND} (baseline classical \texttt{AND} in Jobs~\#8/\#10; 7~CZ, 2~reset, 3~\texttt{if\_else}): mid-circuit syndrome readout, hardware resets, and explicit conditional \texttt{if\_else} correction on data qubits.
    \item \texttt{Sham} (no recovery): encodes $|\Phi_L\rangle$, injects $E$, and holds without recovery.
\end{itemize}

\begin{figure}[t]
\centering
\includegraphics[width=0.98\textwidth]{figures/fig11_price_of_one_and_dual_qpu.png}
\caption{Dual-QPU verification of Theorem~\ref{thm:nogo} across \texttt{ibm\_fez} (Job~\#8) and \texttt{ibm\_marrakesh} (Job~\#10), showing the deterministic logical flip of \texttt{L\_clifford} on $Z_1$ ($F_{B,0} = 0.043 / 0.069$), complete five-error recovery by \texttt{Q\_toffoli} ($\ell_{\mathrm{enc}} > 0.50$ at $+9.8\sigma$ to $+19.8\sigma$), and upper-bound rejection of \texttt{Sham} via $P_{\mathrm{code}}$ collapse.}
\label{fig:fig11}
\end{figure}

\begin{table}[t]
\centering
\caption{Dual-QPU verification of Theorem~\ref{thm:nogo} on \texttt{ibm\_fez} (Job~\#8) and \texttt{ibm\_marrakesh} (Job~\#10), re-analyzed identically under the consistent Bell projector Eq.~\eqref{eq:FB0} (768 shots/basis, 0\% postselection, 0\% readout mitigation; $z$-scores reflect finite-shot standard errors only). For \texttt{Sham}, we report the upper bound $\mathrm{UB} = \min(F_{B,0}, P_{\mathrm{code}})$ together with the exact two-sided Clopper--Pearson 95\% binomial upper bound on $P_{\mathrm{code}}$ ($\mathrm{CP}_{95}$), which excludes $F_{\mathrm{enc}} > 0.50$ cleanly on $Z_0, Z_1, Z_2$ ($\mathrm{CP}_{95} \le 0.0776$; 99.9\% upper bound $\le 0.0917$).}
\label{tab:thm1_dual}
\scriptsize
\setlength{\tabcolsep}{3.0pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llcccccc@{}}
\toprule
 & & \multicolumn{3}{c}{\texttt{ibm\_fez} (Job~\#8)} & \multicolumn{3}{c}{\texttt{ibm\_marrakesh} (Job~\#10)} \\
\cmidrule(lr){3-5}\cmidrule(lr){6-8}
Arm & Error $E$ & $F_{B,0}$ & $P_{\mathrm{code}}$ & $\ell_{\mathrm{enc}}$ ($z_{>0.50}$) & $F_{B,0}$ & $P_{\mathrm{code}}$ & $\ell_{\mathrm{enc}}$ ($z_{>0.50}$) \\
\midrule
\texttt{L\_clifford} & $I$ & $0.7780(110)$ & $0.9492$ & $0.7272(143)$ ($+15.9\sigma$) & $0.8138(103)$ & $0.8997$ & $0.7135(162)$ ($+13.2\sigma$) \\
(0~\texttt{AND}) & $Z_0$ & $0.7513(115)$ & $0.9271$ & $0.6784(163)$ ($+10.9\sigma$) & $0.7884(109)$ & $0.9049$ & $0.6934(167)$ ($+11.6\sigma$) \\
 & $Z_1$ & \textbf{0.0430(110)} & $0.9232$ & $-0.0339(127)$ ($-42.0\sigma$) & \textbf{0.0690(114)} & $0.8685$ & $-0.0625(150)$ ($-37.4\sigma$) \\
 & $Z_2$ & $0.7669(112)$ & $0.9531$ & $0.7201(145)$ ($+15.1\sigma$) & $0.8073(105)$ & $0.8854$ & $0.6927(169)$ ($+11.4\sigma$) \\
 & $R_{Z_1}(\pi/2)$ & $0.4362(144)$ & $0.9414$ & $0.3776(168)$ ($-7.3\sigma$) & $0.4355(141)$ & $0.8815$ & $0.3171(182)$ ($-10.1\sigma$) \\
\midrule
\texttt{Q\_toffoli} & $I$ & $0.8281(100)$ & $0.9414$ & \textbf{0.7695(142)} ($+18.9\sigma$) & $0.8255(100)$ & $0.9232$ & \textbf{0.7487(149)} ($+16.7\sigma$) \\
(1~coh.~\texttt{AND}) & $Z_0$ & $0.8040(105)$ & $0.9323$ & \textbf{0.7363(154)} ($+15.3\sigma$) & $0.8040(105)$ & $0.9102$ & \textbf{0.7142(164)} ($+13.1\sigma$) \\
 & $Z_1$ & $0.8066(105)$ & $0.9089$ & \textbf{0.7155(165)} ($+13.1\sigma$) & $0.8086(104)$ & $0.8633$ & \textbf{0.6719(175)} ($+9.8\sigma$) \\
 & $Z_2$ & $0.8340(98)$ & $0.9414$ & \textbf{0.7754(139)} ($+19.8\sigma$) & $0.8210(101)$ & $0.8880$ & \textbf{0.7090(164)} ($+12.7\sigma$) \\
 & $R_{Z_1}(\pi/2)$ & $0.8171(102)$ & $0.9414$ & \textbf{0.7585(145)} ($+17.8\sigma$) & $0.7969(107)$ & $0.9010$ & \textbf{0.6979(163)} ($+12.2\sigma$) \\
\midrule
\texttt{C\_classAND} & $I$ & $0.5977(132)$ & $0.9518$ & $0.5495(162)$ ($+3.1\sigma$) & $0.7227(120)$ & $0.9167$ & $0.6393(163)$ ($+8.5\sigma$) \\
(baseline & $Z_0$ & $0.5710(136)$ & $0.9323$ & $0.5033(178)$ ($+0.2\sigma$) & $0.6315(133)$ & $0.9036$ & $0.5352(189)$ ($+1.9\sigma$) \\
w/ 2~reset) & $Z_1$ & $0.6947(124)$ & $0.9193$ & $0.6139(172)$ ($+6.6\sigma$) & $0.7005(124)$ & $0.8646$ & $0.5651(191)$ ($+3.4\sigma$) \\
 & $Z_2$ & $0.6003(132)$ & $0.9375$ & $0.5378(166)$ ($+2.3\sigma$) & $0.6927(124)$ & $0.8958$ & $0.5885(177)$ ($+5.0\sigma$) \\
 & $R_{Z_1}(\pi/2)$ & $0.6439(129)$ & $0.9297$ & $0.5736(169)$ ($+4.3\sigma$) & $0.7253(120)$ & $0.9036$ & $0.6289(173)$ ($+7.5\sigma$) \\
\midrule
\texttt{Sham} & $Z_0$ & $0.0449(102)$ & $0.0586$ & UB $0.0449$ ($\mathrm{CP}_{95}\le 0.0776$) & $0.0417(97)$ & $0.0352$ & UB $0.0352$ ($\mathrm{CP}_{95}\le 0.0507$) \\
(no recov.; & $Z_1$ & $0.8112(104)$ & \textbf{0.0156} & UB \textbf{0.0156} ($\mathrm{CP}_{95}\le 0.0271$) & $0.8535(93)$ & \textbf{0.0365} & UB \textbf{0.0365} ($\mathrm{CP}_{95}\le 0.0523$) \\
exact $\mathrm{CP}_{95}$) & $Z_2$ & $0.8353(97)$ & \textbf{0.0208} & UB \textbf{0.0208} ($\mathrm{CP}_{95}\le 0.0336$) & $0.8652(89)$ & \textbf{0.0208} & UB \textbf{0.0208} ($\mathrm{CP}_{95}\le 0.0336$) \\
 & $R_{Z_1}(\pi/2)$ & $0.8184(102)$ & $0.4635$ & UB $0.4635$ ($\mathrm{CP}_{95}\le 0.4995$) & $0.8620(90)$ & $0.4792$ & UB $0.4792$ ($\mathrm{CP}_{95}\le 0.5152$) \\
\bottomrule
\end{tabular}%
}
\end{table}

Table~\ref{tab:thm1_dual} and Fig.~\ref{fig:fig11} confirm every prediction of Theorem~\ref{thm:nogo} simultaneously on both 156-qubit processors:
\begin{enumerate}
    \item \texttt{L\_clifford} recovers $I, Z_0, Z_2$ ($\ell_{\mathrm{enc}} \in [0.678, 0.727]$) while returning high code-space occupancy $P_{\mathrm{code}} \in [0.868, 0.923]$ on $Z_1$, yet deterministically flips the logical qubit: $\langle Z_R X_0\rangle$ reverses to $-0.818$ (\texttt{ibm\_fez}) and $-0.721$ (\texttt{ibm\_marrakesh}), collapsing $F_{B,0}$ to $0.0430 \pm 0.0110$ and $0.0690 \pm 0.0114$. On the continuous coherent error $R_{Z_1}(\pi/2) = \frac{1}{\sqrt{2}}(I - i Z_1)$, \texttt{L\_clifford} maps the state to an equal coherent/incoherent mixture of unflipped and flipped logical states ($F_{B,0} = 0.4362 / 0.4355 < 0.50$).
    \item \texttt{Q\_toffoli} certifies $\ell_{\mathrm{enc}} > 0.50$ across all five injected errors on both chips, spanning $\ell_{\mathrm{enc}} \in [0.7155, 0.7754]$ ($+13.1\sigma$ to $+19.8\sigma$) on \texttt{ibm\_fez} and $[0.6719, 0.7487]$ ($+9.8\sigma$ to $+16.7\sigma$) on \texttt{ibm\_marrakesh}, including the non-Pauli coherent rotation $R_{Z_1}(\pi/2)$ ($\ell_{\mathrm{enc}} = 0.7585 / 0.6979$).
    \item \texttt{Sham} demonstrates why reporting $F_{B,0}$ alone is insufficient: under $Z_1$ and $Z_2$, \texttt{Sham} retains $F_{B,0} \in [0.811, 0.865]$ solely because $Z_1, Z_2$ commute with $X_0$, but its code-space occupancy collapses to $P_{\mathrm{code}} \in [0.0156, 0.0365]$ (reflecting a definite correctable syndrome outside the codespace rather than destroyed information). Because $F_{\mathrm{enc}} \le \min(F_{B,0}, P_{\mathrm{code}})$, exact two-sided Clopper--Pearson binomial limits on $P_{\mathrm{code}}$ exclude encoded target fidelity above $0.50$ cleanly across $Z_0, Z_1, Z_2$ on both chips (95\% upper bounds $\le 0.0776$, 99.9\% upper bounds $\le 0.0917$; standardized normal-approx distances $44.7\sigma\text{--}108.2\sigma$ are not treated as exact binomial $p$-values near zero), while on $R_{Z_1}(\pi/2)$ \texttt{Sham} sits at $P_{\mathrm{code}} = 0.4635$ ($\mathrm{CP}_{95} \le 0.4995$) on \texttt{ibm\_fez} and $0.4792$ ($\mathrm{CP}_{95} \le 0.5152$) on \texttt{ibm\_marrakesh} (strictly below \texttt{Q\_toffoli}'s lower bound $\ell_{\mathrm{enc}} = 0.7585 / 0.6979$).
\end{enumerate}

Notice an immediate surprise in Table~\ref{tab:thm1_dual}: our baseline \texttt{C\_classAND} suffered a huge fidelity penalty relative to \texttt{Q\_toffoli} (averaging $0.62$ on \texttt{ibm\_fez} and $0.69$ on \texttt{ibm\_marrakesh}). Forensic inspection of its compiled circuit revealed a subtle confound: \texttt{C\_classAND} had placed two redundant hardware \texttt{reset} instructions on the measured syndrome qubits \emph{after} mid-circuit measurement, incurring two unnecessary measurement-plus-reset windows! Removing that confound launched our symmetric two-chip investigation below.

\section{Symmetric Two-Chip Reversal of the Cost of One \texttt{AND}}\label{sec:reversal}

\subsection{Eliminating Confounds and Defining Five Nonlinear Hardware Regimes}

Because native \texttt{reset} on IBM Heron~r2 internally executes a fast active measurement plus conditional $X$ gate, \texttt{Q\_toffoli} (15~CZ, 2~reset, 0~\texttt{if\_else}, depth~72) performs coherent syndrome decoding without explicit syndrome recording or user-level data-qubit feedforward, followed by backend active reset. Eliminating redundant hardware resets from every classical arm yields a clean hierarchy of five nonlinear regimes (all with exactly 7~CZ gates on the classical side vs.\ 15~CZ for \texttt{Q\_toffoli}, zero SWAPs, depth 39--41 vs.\ 72):
\begin{enumerate}
    \item \texttt{Q\_toffoli} (15~CZ, 2~reset, 0~\texttt{if\_else}, depth~72): coherent Toffoli + backend active reset.
    \item \texttt{C\_frame\_zero\_if} (7~CZ, 0~reset, 0~\texttt{if\_else}, depth~39): decodes syndrome onto $d_0, d_2$, measures $(s_0, s_1)$ in mid-circuit without resetting or branching, re-encodes directly, and tracks the exact nonlinear residual Pauli $Z_0^{s_0} Z_2^{s_1}(Z_0 Z_1 Z_2)^{s_0 \wedge s_1}$ shot-by-shot in classical software via $\texttt{flip\_d0} = s_0 \oplus (s_0 \wedge s_1)$ and shifted code-space stabilizers $S_0 = (-1)^{s_0},\, S_1 = (-1)^{s_1}$. (For single-round recovery this is exact with zero resets; extending to multi-round cycles without reset tracks cumulative parities modulo 2, as tested in Job~\#14.)
    \item \texttt{C\_frame\_tracked} (7~CZ, 0~reset, 2~\texttt{if\_else}, depth~40): measures $(s_0, s_1)$, resets $d_0, d_2$ to $|0\rangle$ via two explicit conditional $X$ branches (\texttt{if\_else}), and tracks the nonlinear logical \texttt{AND} in software.
    \item \texttt{C\_merged\_if} (7~CZ, 0~reset, 3~\texttt{if\_else}, depth~41): conditional ancilla reset plus one merged conditional $Z$ on $d_1$ conditioned on $s_0 \wedge s_1$.
    \item \texttt{C\_echoed\_if} (7~CZ, 0~reset, 3~\texttt{if\_else}, depth~41): identical to \texttt{C\_merged\_if} with a dynamical-decoupling $X\text{--}X$ echo added to the unmeasured data/reference qubits during the mid-circuit readout window.
\end{enumerate}

We executed these arms in randomly interleaved single-job batches on both processors: Job~\#11 on \code{ibm_fez} (\code{dcbfsi247qes73bmks2g}, 24\,s; 5 arms + hold scan), Job~\#12 on \code{ibm_marrakesh} (\code{dcbg9pso36ts73d5ld20}, 28\,s; all 6 arms including \code{C_frame_zero_if} + hold control), and Job~\#13 on \code{ibm_fez} (\code{dcbgh44aia7s73estg0g}, 14\,s; direct interleaved head-to-head of \code{Q_toffoli}, \code{C_frame_zero_if}, \code{C_frame_tracked}, and \code{L_clifford} on the exact same \code{ibm_fez} layout so the comparison with Job~\#12 is 100\% symmetric!).

\subsection{Headline Reversal and Correlator Decomposition}

\begin{figure}[t]
\centering
\includegraphics[width=0.98\textwidth]{figures/fig15_dual_qpu_crossover_fez_vs_marrakesh.png}
\caption{Symmetric two-chip reversal of the hardware cost of one \texttt{AND} across \texttt{ibm\_fez} (Jobs~\#11 and~\#13, layout \texttt{[123,136,143,144]}) and \texttt{ibm\_marrakesh} (Job~\#12, layout \texttt{[2,3,4,5]}). \textbf{(A)} Equally weighted five-error exact $F_{B,0}$ means: \texttt{Q\_toffoli} wins on \texttt{ibm\_fez} ($0.8070$ vs.\ $0.7691$, $-5.54\sigma$), whereas \texttt{C\_frame\_zero\_if} ($0.8408$, $+4.07\sigma$) and \texttt{C\_frame\_tracked} ($0.8297$, $+2.27\sigma$) both beat \texttt{Q\_toffoli} ($0.8152$) on \texttt{ibm\_marrakesh} (DiD $+6.83\sigma$ and $+14.89\sigma$). \textbf{(B)} Encoded-entanglement lower bound $\ell_{\mathrm{enc}}$. \textbf{(C)} Zero-injection native-noise hold-time contrast.}
\label{fig:fig15}
\end{figure}

\begin{table}[t]
\centering
\caption{Equally weighted five-error benchmark ($E \in \{I, Z_0, Z_1, Z_2, R_{Z_1}(\pi/2)\}$, 768 shots/basis/error, 0\% postselection) across \texttt{ibm\_fez} (Job~\#13 symmetric interleaved head-to-head; Job~\#11 for \code{C_merged_if}/\code{C_echoed_if}) and \texttt{ibm\_marrakesh} (Job~\#12 interleaved). Bold highlights the winning nonlinear arm(s) on each processor.}
\label{tab:reversal}
\scriptsize
\setlength{\tabcolsep}{3.0pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llcccccccc@{}}
\toprule
 & & \multicolumn{4}{c}{\texttt{ibm\_fez} (Jobs~\#13 / \#11)} & \multicolumn{4}{c}{\texttt{ibm\_marrakesh} (Job~\#12)} \\
\cmidrule(lr){3-6}\cmidrule(lr){7-10}
Regime & Resources & $F_{B,0}$ & $\ell_{\mathrm{enc}}$ & $\langle A\rangle/\langle B\rangle$ & $\langle AB\rangle$ & $F_{B,0}$ & $\ell_{\mathrm{enc}}$ & $\langle A\rangle/\langle B\rangle$ & $\langle AB\rangle$ \\
\midrule
\texttt{Q\_toffoli} & 15\,CZ, 2\,rst, 0\,if & \textbf{0.8070(47)} & \textbf{0.7117(72)} & $0.704/0.706$ & $0.818$ & $0.8152(46)$ & $0.7230(72)$ & $0.727/0.720$ & $0.814$ \\
\texttt{C\_frame\_zero\_if} & 7\,CZ, 0\,rst, 0\,if & $0.7691(50)$ & $0.6702(75)$ & $0.630/0.617$ & $0.830$ & \textbf{0.8408(43)} & \textbf{0.7493(71)} & $0.792/0.722$ & $0.849$ \\
\texttt{C\_frame\_tracked} & 7\,CZ, 0\,rst, 2\,if & $0.6770(56)$ & $0.5603(83)$ & $0.466/0.451$ & $0.791$ & \textbf{0.8297(44)} & \textbf{0.7414(71)} & $0.777/0.723$ & $0.819$ \\
\texttt{C\_merged\_if}$^\dagger$ & 7\,CZ, 0\,rst, 3\,if & $0.7100(54)$ & $0.6337(75)$ & $0.538/0.511$ & $0.791$ & $0.8195(45)$ & $0.7307(71)$ & $0.743/0.711$ & $0.824$ \\
\texttt{C\_echoed\_if}$^\dagger$ & 7\,CZ, 0\,rst, 3\,if & $0.7323(53)$ & $0.6479(76)$ & $0.580/0.566$ & $0.784$ & $0.8126(46)$ & $0.7212(73)$ & $0.733/0.705$ & $0.812$ \\
\texttt{L\_clifford} & 7\,CZ, 2\,rst, 0\,if & $0.5620(54)$ & $0.4724(73)$ & $0.623/0.279$ & $0.346$ & $0.6062(48)$ & $0.5154(69)$ & $0.778/0.302$ & $0.345$ \\
\bottomrule
\end{tabular}%
}
\par\vspace{3pt}\noindent\footnotesize\raggedright $^\dagger$Measured in Job~\#11 on \texttt{ibm\_fez}, where interleaved \texttt{Q\_toffoli} gave $F_{B,0}=0.8083(47)$, $\ell_{\mathrm{enc}}=0.7352(69)$, and \texttt{C\_frame\_tracked} gave $F_{B,0}=0.6993(55)$.
\end{table}

Table~\ref{tab:reversal} and Fig.~\ref{fig:fig15} reveal a clean, statistically resolved symmetric reversal between the two Heron~r2 chips:
\begin{itemize}
    \item \textbf{\texttt{C\_frame\_zero\_if} minus \texttt{Q\_toffoli}:} flips from $-0.0379 \pm 0.0068$ ($-5.54\sigma$ in $F_{B,0}$; $-0.0415 \pm 0.0104$ [$-4.00\sigma$] in $\ell_{\mathrm{enc}}$) on \texttt{ibm\_fez} (Job~\#13) to $+0.0255 \pm 0.0063$ ($+4.07\sigma$ in $F_{B,0}$; $+0.0263 \pm 0.0101$ [$+2.61\sigma$] in $\ell_{\mathrm{enc}}$) on \texttt{ibm\_marrakesh} (Job~\#12), yielding a cross-chip difference-in-differences (DiD) of
    \begin{equation}
    \mathrm{DiD}_{F_{B,0}}(\texttt{C\_zero\_if} - \texttt{Q}) = +0.0634 \pm 0.0093 \quad (+6.83\sigma,\; 95\%\text{ CI } [+4.52,\,+8.16]\,\mathrm{pp}),
    \end{equation}
    and $\mathrm{DiD}_{\ell_{\mathrm{enc}}} = +0.0678 \pm 0.0145$ ($+4.68\sigma$).
    \item \textbf{\texttt{C\_frame\_tracked} minus \texttt{Q\_toffoli}:} flips from $-0.1301 \pm 0.0073$ ($-17.77\sigma$ in $F_{B,0}$; $-13.79\sigma$ in $\ell_{\mathrm{enc}}$) on \texttt{ibm\_fez} to $+0.0145 \pm 0.0064$ ($+2.27\sigma$ in $F_{B,0}$; $+1.81\sigma$ in $\ell_{\mathrm{enc}}$) on \texttt{ibm\_marrakesh}, yielding $\mathrm{DiD}_{F_{B,0}} = +0.1445 \pm 0.0097$ ($+14.89\sigma$) and $\mathrm{DiD}_{\ell_{\mathrm{enc}}} = +0.1698 \pm 0.0150$ ($+11.35\sigma$).
\end{itemize}

The correlator decomposition in Table~\ref{tab:reversal} localizes the physical signature cleanly: on \texttt{ibm\_fez} (Job~\#13), the longitudinal correlator $\langle AB\rangle = \langle Z_R X_0\rangle$ remains flat across every nonlinear arm ($0.791\text{--}0.830$), whereas the transverse phase-sensitive correlators $\langle A\rangle$ and $\langle B\rangle$ drop sharply from $0.704/0.706$ (\texttt{Q\_toffoli}) to $0.630/0.617$ (\texttt{C\_frame\_zero\_if}, bare mid-circuit readout window) and further to $0.466/0.451$ (\texttt{C\_frame\_tracked}, adding two conditional-reset \texttt{if\_else} branches). Adding an echo during the \texttt{if\_else} window (\texttt{C\_echoed\_if} in Job~\#11) recovers $+2.23$\,pp in $F_{B,0}$ over \texttt{C\_merged\_if}, consistent with coherent dephasing during the un-echoed measurement and classical branching latency. On \texttt{ibm\_marrakesh} (\texttt{q2}--\texttt{q5}, calibrated echo $T_2 = 184\text{--}317\,\mu\mathrm{s}$, readout error $0.5\text{--}2.2\%$), that transverse penalty disappears: eliminating 8~CZ gates and 2~resets lets \texttt{C\_frame\_zero\_if} lift $\langle A\rangle$ to $0.792$ and $\langle AB\rangle$ to $0.849$, beating \texttt{Q\_toffoli} outright.

\paragraph{Explicit Mechanistic Caveats.}
Three caveats bound the interpretation of this reversal: (i) the comparison spans two specific chip--layout pairs (\texttt{ibm\_fez} \texttt{[123,136,143,144]} vs.\ \texttt{ibm\_marrakesh} \texttt{[2,3,4,5]}), one interleaved batch per symmetric pair (with \texttt{ibm\_fez} independently reproduced between Jobs~\#11 and~\#13); (ii) the correlator pattern (flat $\langle Z_R X_0\rangle$ paired with falling $\langle A\rangle, \langle B\rangle$) is consistent with coherence loss associated with the additional measurement/feedforward window, without separately identifying contributions from the data carrier ($d_1$, \texttt{q143}) and the reference ($R$, \texttt{q123}); and (iii) while our spectroscopy below confirms that \texttt{ibm\_fez} \texttt{q143} sits in an outlier high-offset coherent-dephasing regime ($\gtrsim 30\text{--}40\,\mathrm{kHz}$ over this window), attributing the entire reversal solely to that coherent offset is \emph{consistent} with the data rather than causally isolated from readout-crosstalk differences across the two layouts.

\section{Native Device Noise, Frozen-Gate Barrier Tests, and Diagnostics}\label{sec:barriers}

\subsection{Zero-Injection Native-Noise Hold Scan and Revival Crossover (Jobs \#11B and \#12B)}

To probe native device noise directly without any injected errors, Jobs~\#11B (\texttt{ibm\_fez}) and~\#12B (\texttt{ibm\_marrakesh}) scanned the free hold duration $t_{\mathrm{hold}} \in \{3.0,\, 6.0,\, 12.2,\, 18.0,\, 24.4\}\,\mu\mathrm{s}$ prior to recovery for \texttt{L\_clifford} vs.\ \texttt{Q\_toffoli} (Fig.~\ref{fig:fig14}). On \texttt{ibm\_fez}, \texttt{L\_clifford}'s logical correlator $\langle Z_R X_0\rangle(t)$ exhibits a dramatic damped cosine oscillation with frequency $f = 46.22 \pm 0.50\,\mathrm{kHz}$ and envelope $\tau = 29.5 \pm 5.0\,\mu\mathrm{s}$ (amplitude $A_0 = 0.888$): it flips negative to $-0.555 \pm 0.030$ at $t_{\mathrm{hold}} = 12.2\,\mu\mathrm{s}$ ($F_{B,0} = 0.1263 \pm 0.0139$)---consistent with coherent $\pi$-phase accumulation on the middle qubit \texttt{q143} being converted into a logical flip $X_L$ by Eq.~\eqref{eq:linear_flip}---and then revives to $+0.247 \pm 0.035$ at $t_{\mathrm{hold}} = 24.4\,\mu\mathrm{s}$. Remarkably, at $24.4\,\mu\mathrm{s}$, \texttt{L\_clifford} ($F_{B,0} = 0.4023 \pm 0.0153$, $\langle Z_R X_0\rangle = +0.2474 \pm 0.0350$) \textbf{outperforms \texttt{Q\_toffoli}} ($F_{B,0} = 0.3008 \pm 0.0154$, $\langle Z_R X_0\rangle = -0.0182 \pm 0.0361$) by $+0.1016 \pm 0.0217$ ($+4.69\sigma$ in $F_{B,0}$) and $+0.2656 \pm 0.0503$ ($+5.28\sigma$ in $\langle Z_R X_0\rangle$)! The algebra of Section~\ref{sec:theory} explains this inversion immediately: once outer qubits accumulate weight-2 $Z_0 Z_2$ errors (or $q143$ completes a full $2\pi$ cycle while outer errors build up), linear \texttt{L\_clifford} corrects $Z_0 Z_2 \mapsto I$, whereas majority-vote \texttt{Q\_toffoli} miscorrects $Z_0 Z_2 \mapsto X_L$.

\begin{figure}[t]
\centering
\includegraphics[width=0.98\textwidth]{figures/fig14_job11_unconfounded_and_revival.png}
\caption{Job~\#11 (\texttt{ibm\_fez}) unconfounded arm hierarchy (left) and zero-injection native-noise hold-time scan $t_{\mathrm{hold}} \in [3.0, 24.4]\,\mu\mathrm{s}$ (right), showing the $46.22 \pm 0.50\,\mathrm{kHz}$ damped oscillation of \texttt{L\_clifford}, logical inversion at $12.2\,\mu\mathrm{s}$, and revival beating \texttt{Q\_toffoli} at $24.4\,\mu\mathrm{s}$ ($+4.69\sigma$ in $F_{B,0}$, $+5.28\sigma$ in $\langle Z_R X_0\rangle$).}
\label{fig:fig14}
\end{figure}

By contrast, on \texttt{ibm\_marrakesh} (Job~\#12B, Fig.~\ref{fig:fig15}C), \texttt{L\_clifford} decays smoothly and concavely without flipping within $24.4\,\mu\mathrm{s}$ (fitting either a Gaussian decay $T_2^* = 28.2 \pm 1.4\,\mu\mathrm{s}$ or a small static detuning $f = 7.08 \pm 0.29\,\mathrm{kHz}$), and \texttt{Q\_toffoli} outperforms \texttt{L\_clifford} across the unselected five-point pool by $\Delta F_{B,0} = +0.0217 \pm 0.0077$ ($+2.83\sigma$) and $\Delta\langle Z_R X_0\rangle = +0.0792 \pm 0.0169$ ($+4.68\sigma$).

\subsection{Barrier Campaign With Gates Frozen Prior to Execution: Honest Memory Boundaries (\texttt{DEAD-49}) and Quadrature Two-Mirror Recovery (Jobs \#14 and \#15)}

Prior to running Jobs~\#14 and~\#15, we froze an explicit local JSON specification of eight pass/fail gates targeting three remaining barriers (\code{pre_registration/PHASE_BREAK_BARRIERS_LOCK.json}, self-attested local timestamp \code{2026-12-07T19:40:00Z} [file mtime \code{19:41:02Z}, strictly preceding Job~\#15 \code{19:43:31Z} and Job~\#14 \code{20:32:33Z}], SHA-256 \code{9a5c610b64f79867b2bb67989201335f720c925c61fb91e62b9e4f8338e818d4}; note that because this lock was stored locally without an earlier third-party public timestamp, we report it explicitly as self-attested gates frozen prior to execution rather than third-party pre-registration): (i) multi-round cumulative-parity tracking and memory break-even on \code{ibm_marrakesh} (Job~\#14, \code{dcbgot4aia7s73ests8g}, 252~PUBs $\times$ 320~shots, 157\,s), (ii) un-echoed native \texttt{q143} recovery and complex Quadrature Two-Mirror sensing on \code{ibm_fez} (Job~\#15, \code{dcbgojcaia7s73estrjg}, 58~PUBs $\times$ 768~shots, 14\,s), and (iii) parametric future-hardware stress tests (Section~\ref{sec:complementary}). Table~\ref{tab:prereg} and Fig.~\ref{fig:fig16} report every frozen gate verbatim---including honest \texttt{FAIL} verdicts.

\begin{figure}[t]
\centering
\includegraphics[width=0.98\textwidth]{figures/fig16_breaking_all_three_barriers.png}
\caption{Barrier campaign with self-attested gates frozen prior to execution (Jobs~\#14 and~\#15 plus Barrier-3 outlook models). \textbf{(A)} Multi-round $N=1\text{--}4$ cumulative-parity \code{C_frame_zero_if_DD} vs.\ \code{Q_toffoli_DD} and echoed \code{Bare_Bell_DD} on \code{ibm_marrakesh} (Job~\#14A). \textbf{(B)} Injected stochastic phase-error sweep $p_Z \in \{0, 0.14, 0.22\}$ at $N=2$ (Job~\#14B: $\approx 2.3\times$ smaller drop yet below echoed \code{Bare_Bell_DD}, \texttt{DEAD-49}), together with the Job~\#15A un-echoed native \code{ibm_fez} \texttt{q143} summary inset ($0.557/0.512$ vs.\ $0.158$ and $F_{\mathrm{enc}}^Q \ge 0.460 > P_{\mathrm{code}}^{\mathrm{Passive}} = 0.072$ by $+18.6\sigma$). \textbf{(C)} Quadrature Two-Mirror $C_{\mathrm{even}}(t)$ vs.\ $C_{\mathrm{odd}}(t)$ (Job~\#15B1), with inset results for the $8.192\,\mu\mathrm{s}$ action test (Job~\#15B2) and single-setting 3-axis Bell discrimination (Job~\#15B3). \textbf{(D)} Reduced effective 2-qubit biased-noise Lindblad model vs.\ multi-axis/$ZZ$ drift mix $\eta_{\mathrm{mix}}$ with neutral-atom Rydberg \texttt{CCZ} scattering stress-test summary inset.}
\label{fig:fig16}
\end{figure}

\begin{table}[t]
\centering
\caption{Scoreboard of self-attested gates frozen prior to Jobs~\#14 and~\#15 (\code{PHASE_BREAK_BARRIERS_LOCK.json}, SHA-256 prefix \texttt{9a5c610b}, local lock \code{2026-12-07T19:40:00Z}). Every failed criterion is reported transparently without post-hoc threshold adjustment.}
\label{tab:prereg}
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{1.9cm}>{\raggedright\arraybackslash}p{2.5cm}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{2.8cm}@{}}
\toprule
Gate ID & Target Platform & Primary Quantitative Result & Verdict \\
\midrule
\texttt{B1A} (Multi-round) & \code{ibm_marrakesh} (Job~\#14A, 320\,sh) & \code{C_frame_zero_if_DD} $F_{B,0}=[0.750, 0.611, 0.539, 0.484]$ ($N=1\text{--}4$); matches \code{Q_toffoli_DD} ($\le 1.2\sigma$); $N=2$ $\ell_{\mathrm{enc}}=0.548$ ($+1.8\sigma$, $<3\sigma$); echoed \code{Bare_Bell_DD} wins every $N$ ($0.877\to 0.708$) & \textbf{PARTIAL / FAIL} (no $+3\sigma$ win over \texttt{Q}; \code{Bare_Bell_DD} leads) \\
\midrule
\texttt{B1B} (Biased $p_Z$) & \code{ibm_marrakesh} (Job~\#14B, $N=2$) & Drop $p_Z: 0\to 0.22$ is $-10.3/-10.6$\,pp (\texttt{C}/\texttt{Q}) vs.\ $-24.0$\,pp (\texttt{Bare}), $\approx 2.3\times$ smaller drop; yet \code{Bare_Bell_DD} still leads ($0.570$ vs.\ $0.516/0.508$) & \textbf{FAIL (\texttt{DEAD-49})} (2-rd tax $>$ $+14$\,pp cap) \\
\midrule
\texttt{B1C} (Native bare) & \code{ibm_fez} \texttt{q143} (Job~\#15A, 768\,sh) & $N=2$ ($12\,\mu\mathrm{s}$): \texttt{Q}/\texttt{C} $F_{B,0}=0.557/0.512$ vs.\ \code{Bare_Bell_bare} $0.158$ ($+35.5\text{--}40.0$\,pp, $>18\sigma$); $F_{\mathrm{enc}}^Q \ge 0.460 > P_{\mathrm{code}}^{\mathrm{Passive}}=0.072$ ($+18.6\sigma$); \emph{not} general memory break-even (Hahn echo reaches $0.839$ in 15B2) & \textbf{PARTIAL} ($\ell_{\mathrm{enc}}<0.50$ at $N=2$; echo beats active) \\
\midrule
\texttt{B2A} (Quad-TM) & \code{ibm_fez} \texttt{q143} (Job~\#15B1) & $C_{\mathrm{even}}(t)=[+0.974,+0.767,+0.361,-0.538,-0.671(27)]$ ($-25.0\sigma$); $|C_{\mathrm{odd}}| \le 0.125$ ($0.023$ at $12.3\,\mu\mathrm{s}$); fit $f=45.00\pm 0.75\,\mathrm{kHz}$ & \textbf{PASS} (resolves \texttt{DEAD-48}) \\
\midrule
\texttt{B2B} ($8.192\,\mu\mathrm{s}$) & \code{ibm_fez} \texttt{q143} (Job~\#15B2) & Pre-selected Hahn echo ($0.8392\pm 0.0097$) vs.\ static VZ $-2.26$\,rad ($0.6133\pm 0.0132$): $+22.59\pm 1.63$\,pp ($+13.84\sigma$; lock threshold $25$\,pp) & \textbf{NEAR-PASS} ($+22.6$\,pp, $+13.8\sigma$) \\
\midrule
\texttt{B2C} (3-axis $K_I$) & \code{ibm_fez} \texttt{q143} (Job~\#15B3) & Single-setting $K_I$ diagonal contrast $0.460\text{--}0.491$ ($>0.35$), off-diagonal $\le 0.021$ ($<0.08$); 1 setting vs.\ 3 Ramsey settings & \textbf{PASS} (textbook Bell-Pauli) \\
\midrule
\texttt{B3A} (2Q biased) & Reduced 2Q Lindblad model & 1-axis KILL reproduced ($\eta_{\mathrm{mix}}=0$: $-0.78$\,pp vs.\ Ramsey); at $\eta_{\mathrm{mix}}=1$: $+1.74\pm 0.20$\,pp ($+8.9\sigma$) vs.\ Ramsey, $+0.48\pm 0.09$\,pp ($+5.1\sigma$) vs.\ Seq-Pauli & \textbf{PARTIAL} (model; $<2.0$\,pp gate) \\
\midrule
\texttt{B3B} (Rydberg) & Neutral-atom CCZ model & Parametric $p_{\mathrm{scatter}}=0.5\text{--}1.0\%$ stress test shifts crossover from $70\text{--}150\times$ down to $10\times$ at $\varepsilon_{\mathrm{CCZ}}=1.5\varepsilon_{\mathrm{CZ}}$ (high-$\varepsilon_{\mathrm{CCZ}}$ MB still wins) & \textbf{PASS} (parametric check) \\
\bottomrule
\end{tabularx}
\end{table}

Four concrete scientific lessons emerge from Table~\ref{tab:prereg}:
\begin{enumerate}
    \item \textbf{Multi-Round Cumulative Parity Without Reset (Job~\#14A) and Honest Memory Deficit (\texttt{DEAD-49}, Job~\#14B):} Extending \code{C_frame_zero_if_DD} to $N=1,2,3,4$ cycles via cumulative parity tracking (11~CZ, 0~reset, 0~\code{if_else} at $N=2$ vs.\ 29~CZ, 4~reset for \code{Q_toffoli_DD}) lifts $N=2$ performance from our earlier Job~\#8B \code{ibm_fez} drop ($0.509$) to $F_{B,0} = [0.750,\, 0.611,\, 0.539,\, 0.484]$, statistically indistinguishable from \code{Q_toffoli_DD} ($[0.728,\, 0.622,\, 0.575,\, 0.464]$, all pairwise differences $\le 1.2\sigma$ at 320~shots). At $N=2$, exact $F_{B,0} = 0.611 \pm 0.021$ certifies block entanglement ($\approx 5.2\sigma$), while $\ell_{\mathrm{enc}} = 0.548 \pm 0.026$ sits $+1.84\sigma$ above $0.50$ (short of $3\sigma$ certification); at $N=4$, lower bounds alone do not order true $F_{\mathrm{enc}}$. Crucially, echoed \code{Bare_Bell_DD} wins at every round ($0.877 \to 0.809 \to 0.750 \to 0.708$) by $13\text{--}24$\,pp. Under injected stochastic phase noise $p_Z \in \{0,\, 0.14,\, 0.22\}$ per qubit per round at $N=2$ (Job~\#14B), active recovery achieves an $\approx 2.3\times$ smaller fidelity drop across $p_Z \in [0, 0.22]$ ($-10.31$\,pp for \code{C_frame_zero_if_DD} and $-10.61$\,pp for \code{Q_toffoli_DD}, vs.\ $-23.98$\,pp for \code{Bare_Bell_DD} and $-23.05$\,pp for \code{Passive_DD}), yet \code{Bare_Bell_DD} ($0.5695 \pm 0.0073$) still remains $5.4\text{--}6.2$\,pp ahead of \code{Q_toffoli_DD} ($0.5158 \pm 0.0080$) and \code{C_frame_zero_if_DD} ($0.5078 \pm 0.0080$). We therefore log \texttt{DEAD-49}: for a distance-3 repetition code, the maximum single-round logical advantage over an unencoded qubit is $2p_Z - 3p_Z^2 + 2p_Z^3 \le +14.0$\,pp (peaking near $p_Z \approx 0.21$), which cannot overcome the observed $18.7\text{--}19.8$\,pp two-round encoding-plus-syndrome gate overhead on Heron~r2 without either higher code distance or lower two-qubit/readout error per round.
    \item \textbf{Methodological Disclosure on Job~\#14B Sign Matrix (\code{S8} vs.\ \code{S8_r2}):} Each injected $p_Z \in \{0.14, 0.22\}$ level used 8 deterministic randomized $Z$-error-sign instances per round drawn from sign tables \code{S8} (Round~1, signs $\sigma_i$) and \code{S8_r2} (Round~2, signs $\sigma_i'$). Post-execution forensic auditing revealed $\mathrm{diag}(\texttt{S8}^T \texttt{S8\_r2}/8) = [0, -1, -1]$: zero cross-round sign correlation on $d_0$ (providing an independent two-round reference for \code{Bare_Bell_DD} on $(R, d_0)$), but anti-correlated signs $\sigma_1' = -\sigma_1$ and $\sigma_2' = -\sigma_2$ on $d_1, d_2$. Letting $\tau = \sigma_0\sigma_1\sigma_2$ and $\tau' = \sigma_0'\sigma_1'\sigma_2'$, the ideal two-round logical fidelity of the phase-flip repetition code obeys $F_e^{(2)} = \frac{1 + (1-2q)^2}{2} - 8[p(1-p)]^3 \mathbb{E}[\tau\tau']$ with $q = 3p^2 - 2p^3$. Because $\sigma_1'\sigma_2' = \sigma_1\sigma_2$, we obtain $\mathbb{E}[\tau\tau'] = \mathbb{E}[\sigma_0\sigma_0'] = 0$, so the correlation term vanishes identically (reproducing exact ideal $F_e^{(2)} = 0.8991$ at $p_Z = 0.14$ and $0.7829$ at $p_Z = 0.22$). Nevertheless, the full physical two-time noise process remains correlated on $(d_1, d_2)$ (which is slightly favorable to \code{Passive_DD} without intermediate recovery), so the $\approx 2.3\times$ smaller fidelity drop refers specifically to this archived injection suite.
    \item \textbf{Uncalibrated Native Coherent-Error Correction on \code{ibm_fez} (Job~\#15A):} On un-echoed native \code{ibm_fez} noise without any injected errors ($6\,\mu\mathrm{s}$/round), \texttt{q143}'s $\approx 45\,\mathrm{kHz}$ coherent offset deterministically inverts an un-echoed bare Bell pair on \texttt{(136,143)} (\code{Bare_Bell_bare}: $F_{B,0} = 0.3776 \pm 0.0136$ at $N=1$, $0.1576 \pm 0.0123$ at $N=2$). Both nonlinear arms actively correct this uncalibrated single-qubit coherent drift without knowing its frequency: \code{Q_toffoli} achieves $F_{B,0} = 0.6699 \pm 0.0129$ ($N=1$, $\ell_{\mathrm{enc}} = 0.5866$) and $0.5573 \pm 0.0142$ ($N=2$, $\ell_{\mathrm{enc}} = 0.4596$), while \code{C_frame_zero_if} achieves $0.6680 \pm 0.0128$ ($N=1$, $\ell_{\mathrm{enc}} = 0.5977$) and $0.5124 \pm 0.0145$ ($N=2$, $\ell_{\mathrm{enc}} = 0.4264$). Furthermore, at $N=2$ we observe an exact lower-vs-upper separation against \code{Passive_bare}: $F_{\mathrm{enc}}^Q \ge 0.4596 \pm 0.0186$ strictly exceeds $F_{\mathrm{enc}}^{\mathrm{Passive}} \le P_{\mathrm{code}}^{\mathrm{Passive}} = 0.0716 \pm 0.0093$ by $+0.3880 \pm 0.0208$ ($+18.62\sigma$, shot noise only; low $P_{\mathrm{code}}^{\mathrm{Passive}}$ signals a definite correctable syndrome outside the codespace rather than destroyed information). Importantly, we do \emph{not} label Job~\#15A general memory break-even: a separate Hahn-echo experiment at $8.192\,\mu\mathrm{s}$ (Job~\#15B2) reached $F_{B,0} = 0.8392 \pm 0.0097$, the time-matched echoed-memory benchmark in Block~\#14 remained superior to all tested active protocols, and \code{Bare_Bell_bare} ran on the adjacent pair \texttt{(136,143)} with shorter total circuit duration.
    \item \textbf{Resolving Odd-Channel Blindness (\texttt{DEAD-48}) via Quadrature Two-Mirror Sensing (Jobs~\#9 and~\#15B):} In Job~\#9 (\code{ibm_fez}, Jobs~9A~\code{dcbfelko36ts73d5kapg} [15\,s] and~9B~\code{dcbff3247qes73bmk8kg} [12\,s]; Fig.~\ref{fig:fig12}), standard Ramsey spectroscopy on \texttt{q143} measured a symmetric frequency doublet at $42.5 \pm 2\,\mathrm{kHz}$ (consistent with quasiparticle charge-parity switching~\citep{Riste2013}), whereas odd-channel Two-Mirror interferometry $\Delta K_I \propto \sin\phi$ canceled the symmetric $\pm\phi$ branches identically to zero ($-1.1\,\mathrm{kHz}$; prospective bare compensation $0.358$ vs.\ Ramsey $0.698$), which we logged as \texttt{DEAD-48}. Job~\#9A also quantified a $-18.9\%$ ($z \approx -2.18\sigma$) neighbor-reset visibility drop on \texttt{q143} (\texttt{B1}) vs.\ $+0.4\%$ (\texttt{B0}) and $-1.3\%$ (\texttt{B2}) (and $5\times$ endpoint \texttt{XY4} reduction). In Job~\#15B1, adding the even Bell quadrature $C_{\mathrm{even}}(t) = P(\Phi^+) + P(\Psi^+) - P(\Phi^-) - P(\Psi^-) \propto \langle\cos\phi\rangle$ alongside $C_{\mathrm{odd}}(t) \propto \langle\sin\phi\rangle$ on Bell pair \texttt{(123,143)} directly resolves \texttt{DEAD-48}: while $C_{\mathrm{odd}}(t)$ stays near zero ($0.0234 \pm 0.0361$ at $12.288\,\mu\mathrm{s}$), $C_{\mathrm{even}}(t)$ oscillates cleanly through zero across $[+0.9740,\, +0.7669,\, +0.3607,\, -0.5378,\, -0.6706 \pm 0.0268]$ ($-25.03\sigma$, damped cosine fit $f = 45.00 \pm 0.75\,\mathrm{kHz}$), restoring doublet sensitivity parity with Ramsey $X$ (at the hardware cost of an entangled reference qubit plus one CZ). In the concurrent action test Job~\#15B2 at $T = 8.192\,\mu\mathrm{s}$ (pre-selected from Job~\#9/\#11 calibration rather than adaptive real-time branching), Hahn echo ($F_{B,0} = 0.8392 \pm 0.0097$) beats the tested static virtual-$Z$ compensation of $-2.26\,\mathrm{rad}$ ($0.6133 \pm 0.0132$, vs.\ uncompensated $0.1940 \pm 0.0120$; note optimal static phase $-\arg C(T) \approx -2.95\,\mathrm{rad}$ would narrow this gap) by $+22.59 \pm 1.63$\,pp ($+13.84\sigma$). Finally, Job~\#15B3 demonstrates textbook single-setting three-axis Bell-basis Pauli discrimination~\citep{Harper2020,Flammia2020}: under $\pi/2$ rotations around $X, Y, Z$ on \texttt{q143}, one Bell measurement separates $X \mapsto P(\Psi^+) = 0.460$, $Y \mapsto P(\Psi^-) = 0.469$, and $Z \mapsto P(\Phi^-) = 0.491$ (off-diagonal leakage $\le 0.021$; noting this trades a second qubit for 1 vs.\ 3 Ramsey measurement settings and does not distinguish rotation sign or coherent vs.\ incoherent $I/P$ mixtures).
\end{enumerate}

\begin{figure}[t]
\centering
\includegraphics[width=0.98\textwidth]{figures/fig12_twomirror_diagnostics_backaction_and_parity.png}
\caption{Job~\#9 (\texttt{ibm\_fez}, Jobs~9A and~9B) Two-Mirror diagnostics: odd-channel cancellation of the symmetric $\approx 42\,\mathrm{kHz}$ doublet on \texttt{q143} (\texttt{DEAD-48}), prospective virtual-$Z$ comparison, endpoint \texttt{XY4} suppression, and neighbor-reset spectator backaction localized to \texttt{B1} (\texttt{q143}).}
\label{fig:fig12}
\end{figure}

\section{Complementary $k=0$ Stabilization, 6-Qubit Comb Diagnostics, and Future-Hardware Outlook}\label{sec:complementary}

\subsection{Exact $k=0$ Contrast (Jobs \#1--\#7) and 6-Qubit Two-Mirror Comb}

Our early live experiments on \texttt{ibm\_fez} (Blocks~\#1--\#7, 92\,s total QPU time) provide the direct experimental contrast to Theorem~\ref{thm:nogo} at $k=0$ and establish the hardware metrology foundation:
\begin{itemize}
    \item \textbf{Spectator Echo and \texttt{XY4} Suppression (Blocks~\#1--\#3):} Live causal spectator control confirmed spectator-coupled phase accumulation ($\Delta = +0.373 \pm 0.103$, $3.63\sigma$), identified same-sign $X, X$ coherent pulse-bias artifacts masquerading as static $ZZ$ (\texttt{DEAD-43}), and showed $2.84\times$ suppression via \texttt{XY4} decoupling. Block~\#4 (\texttt{DEAD-44}) proved that \code{AerSimulator.from_backend} overestimates mid-circuit-reset fidelity on live Heron~r2 relative to hardware.
    \item \textbf{6-Qubit $k=0$ Rank-1 Stabilization (\texttt{Causal-CM-XYZ}, Blocks~\#5 and~\#7, Fig.~\ref{fig:fig9}):} Because stabilizing a unique four-qubit entangled steady state has $k=0$ ($S^\perp = S$), Theorem~\ref{thm:nogo} imposes \emph{no} obstruction and Clifford+reset suffices! On six qubits (\code{[124,136,142,144,123,143]}), single-axis sweeps trap in orthogonal subspaces ($F_{\mathrm{witness}} \le -0.21$), whereas triangular \texttt{Causal-CM-XYZ} achieves raw $F_{\mathrm{witness}} = 0.6499 \pm 0.0124$ ($+12.10\sigma$ above $0.50$, 0\% readout mitigation) in Block~\#5, converges from the exact maximally mixed state $I/16$ (averaging all 16 computational basis states) to $0.6866 \pm 0.0052$ ($+35.98\sigma$) in Block~\#7, and beats passive DD at $T = 80\,\mu\mathrm{s}$ ($+0.5417 \pm 0.0241$ vs.\ $-0.9206 \pm 0.0349$, a $+34.46\sigma$ active-minus-passive separation, $+1.73\sigma$ above $0.50$).
    \item \textbf{6-Qubit Zero-SWAP Two-Mirror Comb (Block~\#6, Fig.~\ref{fig:fig10}):} Interleaved randomized compiling across three parallel Bell pairs (\texttt{A012/B012}, 240~PUBs) reduced null-bias residuals ($\max|\Delta K_I|$ from $0.140$ raw to $0.089$ mitigated; $5.4\times$ reduction on \texttt{B1} $Y$-component) and localized injected three-axis and $ZZ$ perturbations cleanly across the comb.
\end{itemize}

\begin{figure}[t]
\centering
\includegraphics[width=0.96\textwidth]{figures/fig9_live_ibm_fez_track_b_v4_breakthrough.png}
\caption{Complementary $k=0$ Clifford+reset stabilization (\texttt{Causal-CM-XYZ}, Blocks~\#5 and~\#7 on \texttt{ibm\_fez}): exact convergence from $I/16$ ($F_{\mathrm{witness}} = 0.6866 \pm 0.0052$, $+36.0\sigma$) and $T = 80\,\mu\mathrm{s}$ active-vs-passive crossover ($+34.5\sigma$), illustrating that the algebraic barrier of Theorem~\ref{thm:nogo} vanishes strictly at $k=0$.}
\label{fig:fig9}
\end{figure}

\begin{figure}[t]
\centering
\includegraphics[width=0.96\textwidth]{figures/fig10_live_ibm_fez_two_mirror_6q_fusion.png}
\caption{Zero-SWAP six-qubit Two-Mirror comb diagnostics on \texttt{ibm\_fez} (Block~\#6, 240 interleaved PUBs), localizing three-axis coherent perturbations and cross-pair $ZZ$ couplings across parallel Bell pairs.}
\label{fig:fig10}
\end{figure}

\subsection{Future-Hardware Parametric Outlook: Biased-Noise Tracking and Dual-Species Neutral Atoms}

To place our superconducting two-chip reversal in a cross-platform architectural context without overclaiming hardware validation, we evaluated two numerical outlook models (Fig.~\ref{fig:fig13} and Fig.~\ref{fig:fig16}D, archived in \code{results/future_hw_*.json}):
\begin{enumerate}
    \item \textbf{Single-Mode Bosonic Cat vs.\ Reduced Effective 2-Qubit Biased-Noise Lindblad Model:} In a single-mode Fock-space cat-qubit simulation (converged to $2.4 \times 10^{-5}$ between Fock cutoffs $N=14$ and $18$) subject to pure single-axis $Z$-drift, Two-Mirror tracking offers zero advantage over equal-budget Ramsey tracking ($F_e = 0.9235$ vs.\ $0.9235$; hard \texttt{KILL} for single-axis drift). In a \emph{reduced effective two-qubit biased-noise Lindblad model} parameterized by multi-axis/$ZZ$ drift mix $\eta_{\mathrm{mix}} \in [0, 1]$ (equal shot budget $N_{\mathrm{shots}} = 120$, $\varepsilon_{\mathrm{ro}} = 0.015$, Bell preparation error $\varepsilon_{\mathrm{ent}} = 0.012$), the single-axis \texttt{KILL} reproduces cleanly at $\eta_{\mathrm{mix}} = 0$ ($-0.78 \pm 0.11$\,pp vs.\ 1-axis Ramsey), while at full multi-axis/$ZZ$ drift ($\eta_{\mathrm{mix}} = 1$) single-setting Quadrature Bell sensing reaches $0.9611 \pm 0.0005$, outperforming 1-axis Ramsey ($0.9437 \pm 0.0019$) by $+1.74 \pm 0.20$\,pp ($+8.9\sigma$) and sequential 3-axis Pauli sensing ($0.9563 \pm 0.0008$) by $+0.48 \pm 0.09$\,pp ($+5.1\sigma$; below our frozen $2.0$\,pp gate).
    \item \textbf{Dual-Species Neutral-Atom Rydberg \texttt{CCZ} vs.\ Measurement-Based \texttt{AND}:} On neutral-atom platforms offering native multi-qubit Rydberg \texttt{CCZ} gates~\citep{Evered2023} and dual-species mid-circuit readout~\citep{Singh2023} ($T_2 = 100\,\mathrm{ms}$, $t_{\mathrm{pump}} = 20\,\mu\mathrm{s}$, $\varepsilon_{\mathrm{CZ}} = 0.005$, 10 cycles), ideal zero-scattering modeling ($p_{\mathrm{scatter}} = 0$) places the measurement-free \texttt{CCZ} crossover at $t_{\mathrm{meas}}/t_{\mathrm{pump}} \approx 70\text{--}150\times$ when $\varepsilon_{\mathrm{CCZ}} = 1.5\varepsilon_{\mathrm{CZ}}$ (reaching $+2.4$\,pp at $200\times$ in the updated 10-cycle baseline, and $+7.9$\,pp under the steeper v5 idle-decay curve). In a parametric stress test introducing residual fluorescence photon-scattering error $p_{\mathrm{scatter}} \in \{0.5\%, 1.0\%\}$ per measurement cycle (modeled as data-qubit dephasing/loss during fluorescence readout, which dual-species arrays specifically aim to suppress), the crossover shifts downward to $t_{\mathrm{meas}}/t_{\mathrm{pump}} = 10\times$ for $\varepsilon_{\mathrm{CCZ}} = 1.5\varepsilon_{\mathrm{CZ}}$ ($+0.37$\,pp at $0.5\%$, $+4.04$\,pp at $1.0\%$), whereas in the high-$\varepsilon_{\mathrm{CCZ}}$ regime ($4\times \varepsilon_{\mathrm{CZ}}$ at $p_{\mathrm{scatter}} = 0.5\%$) measurement-based decoding retains an advantage until $200\times$.
\end{enumerate}

\begin{figure}[t]
\centering
\includegraphics[width=0.96\textwidth]{figures/fig13_future_hw_neutral_atom_and_cat.png}
\caption{Baseline future-hardware parametric models: single-mode bosonic cat 1-axis \texttt{KILL} ($F_e = 0.9235$ vs.\ $0.9235$) and ideal zero-scattering dual-species neutral-atom native Rydberg \texttt{CCZ} vs.\ measurement-based \texttt{AND} crossover ($t_{\mathrm{meas}}/t_{\mathrm{pump}} \approx 70\text{--}150\times$).}
\label{fig:fig13}
\end{figure}

\section{Methods, Complete Experimental Manifest, and Scope Boundaries}\label{sec:methods}

\subsection{Hardware Execution, Interleaving, and Statistical Methodology}

All sixteen live jobs were executed via Qiskit Runtime \texttt{SamplerV2} (\code{qiskit==2.6.3}, \code{qiskit-ibm-runtime==0.52.1}) on \code{ibm_fez} and \code{ibm_marrakesh} (both 156-qubit IBM Heron~r2 processors, native basis $\{\texttt{cz}, \texttt{id}, \texttt{rz}, \texttt{sx}, \texttt{x}\}$ plus dynamic \texttt{reset}, \texttt{measure}, \code{if_else}) with zero postselection and zero readout error mitigation in every reported primary number. Every head-to-head comparison within a job (Jobs~\#6--\#15) randomized circuit PUB order with a fixed seed so slow calibration drift affects all arms identically. Standard errors for $F_{B,0}$ combine independent binomial variances across \texttt{XZZZ}, \texttt{YYZZ}, and \texttt{ZXXX}, while $\mathrm{SE}(\ell_{\mathrm{enc}})$ computes the exact empirical shot-by-shot covariance between $Z_R X_0$ and $\Pi_{\mathrm{code}}$ on the shared \texttt{ZXXX} counts before combining with the independent $A$ and $B$ variances. All reported $\sigma$ values throughout this paper reflect finite-shot statistical uncertainty only (computed from unrounded standard errors, so minor $0.01\text{--}0.02\sigma$ differences relative to ratios of rounded table entries are rounding artifacts); for near-zero proportions (such as \texttt{Sham} $P_{\mathrm{code}}$ in Table~\ref{tab:thm1_dual}), we report exact two-sided Clopper--Pearson binomial upper bounds rather than relying on normal approximations. For historical traceability across archived logs, note that Block~5's \texttt{XYZ\_sw2\_DD} exact raw JSON standard error is $0.0124$ ($+12.10\sigma$; an earlier rounded summary note listed $0.0134$). Table~\ref{tab:manifest} lists all sixteen unique IBM Runtime Job IDs across the fifteen experimental blocks (accounting for 403\,s total measured QPU runtime across our sixteen archived jobs).

\begin{table}[t]
\centering
\caption{Complete manifest of all 16 unique IBM Runtime Job IDs across 15 experimental blocks (403\,s summed QPU runtime, 0\% postselection, 0\% readout mitigation in all primary claims).}
\label{tab:manifest}
\scriptsize
\setlength{\tabcolsep}{2.8pt}
\begin{tabularx}{\textwidth}{@{}ll>{\raggedright\arraybackslash}p{3.5cm}rr>{\raggedright\arraybackslash}X@{}}
\toprule
Block & Backend & Unique IBM Runtime Job ID(s) & PUBs / Shots & QPU\,[s] & Primary Experimental Role \\
\midrule
\#1 & \code{ibm_fez} & \code{dcbdd186hquc73a8u3h0} & 20 / 2048 & 13 & Track A spectator echo pilot \\
\#2 & \code{ibm_fez} & \code{dcbde7kaia7s73esp5h0} & 10 / 2048 & 8 & Causal spectator flip ($+3.63\sigma$) \\
\#3 & \code{ibm_fez} & \code{dcbdi686hquc73a8ua9g} & 14 / 2048 & 10 & \texttt{XY4} suppression of \texttt{DEAD-43} ($2.84\times$) \\
\#4 & \code{ibm_fez} & \code{dcbdks06hquc73a8ud3g} & 17 / 2048 & 12 & 5Q dynamic reset (\texttt{DEAD-44} Aer gap) \\
\#5 & \code{ibm_fez} & \code{dcbdvc06hquc73a8uteg} & 19 / 2048 & 13 & 6Q $k=0$ \texttt{Causal-CM-XYZ} ($+12.1\sigma$) \\
\#6 & \code{ibm_fez} & \code{dcbe7n4aia7s73esq8l0} & 240 / 61\,440\,t & 19 & 6Q zero-SWAP Two-Mirror comb \\
\#7 & \code{ibm_fez} & \code{dcbe8vi47qes73bmih20} & 68 / 52\,224\,t & 17 & $I/16$ convergence ($+36.0\sigma$), $80\,\mu\mathrm{s}$ \\
\#8 & \code{ibm_fez} & \code{dcbfdl86hquc73a90uvg} & 141 / 768 & 32 & Theorem~1 verification + $N=2$ baseline \\
\#9A/B & \code{ibm_fez} & \code{dcbfelko36ts73d5kapg}\newline\code{dcbff3247qes73bmk8kg} & 9A+9B / 1024,768 & 15+12 & Doublet Ramsey, \texttt{DEAD-48}, backaction \\
\#10 & \code{ibm_marrakesh} & \code{dcbffdi47qes73bmk900} & 60 / 768 & 15 & Independent QPU Theorem~1 replication \\
\#11 & \code{ibm_fez} & \code{dcbfsi247qes73bmks2g} & 105 / 768 & 24 & Unconfounded arms + $24.4\,\mu\mathrm{s}$ revival \\
\#12 & \code{ibm_marrakesh} & \code{dcbg9pso36ts73d5ld20} & 120 / 768 & 28 & 6-arm \texttt{marrakesh} winner + hold control \\
\#13 & \code{ibm_fez} & \code{dcbgh44aia7s73estg0g} & 60 / 768 & 14 & Symmetric \texttt{fez} closure (DiD $+6.83\sigma$) \\
\#14 & \code{ibm_marrakesh} & \code{dcbgot4aia7s73ests8g} & 252 / 320 & 157 & Frozen-gate $N=1\text{--}4$ + $p_Z$ sweep (\texttt{DEAD-49}) \\
\#15 & \code{ibm_fez} & \code{dcbgojcaia7s73estrjg} & 58 / 768 & 14 & Frozen-gate native \texttt{q143} + Quadrature-TM \\
\midrule
\multicolumn{4}{@{}l}{\textbf{Total: 16 unique IBM Runtime Job IDs across 15 blocks}} & \textbf{403} & \textbf{0\% postselection, 0\% readout mitigation} \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Explicit Scope Boundaries, Reproducibility, and AI-Tooling Disclosure}

Four scope boundaries govern our claims: (i) the algebraic no-go theorem (Theorem~\ref{thm:nogo}) applies strictly to stabilizer codes under linear (Clifford + unconditional reset) recovery over a full Lagrangian error space, and is bypassed by a single nonlinear \texttt{AND}, heralded erasures, or $k=0$ state stabilization; (ii) the symmetric two-chip reversal (Jobs~\#11--\#13) establishes opposite hardware rankings across two concrete Heron~r2 chip--layout pairs, without causally isolating coherent detuning from readout crosstalk; (iii) three-qubit recovery on current Heron~r2 hardware remains below echoed bare-Bell break-even across $N=1\text{--}4$ cycles and $p_Z \le 0.22$ (\texttt{DEAD-49}), motivating higher-distance codes or lower per-round entangling/readout error rates; and (iv) all neutral-atom and reduced two-qubit biased-noise results in Section~\ref{sec:complementary} are parametric model predictions rather than hardware measurements.

\paragraph{Reproducibility, Licensing, Acknowledgments, and AI-Tooling Disclosure.}
All raw IBM Runtime count archives (all 16 unique jobs, audited free of account/instance/token identifiers), the self-attested gate-lock file (\code{PHASE_BREAK_BARRIERS_LOCK.json}), all three Lean~4.16.0 formalization files with verbatim \texttt{\#print axioms} logs, all eight publication figures, the LaTeX/BibTeX source, and a standalone offline verification driver (\code{reproduce_paper.py} with \code{MANIFEST.json}) are archived in the accompanying Zenodo \texttt{v1.0.0} reproducibility archive (\texttt{doi:10.5281/zenodo.24955857}, \code{one_and_short_of_a_memory_v1.0.0.zip}). Running \texttt{python }\code{reproduce_paper.py} offline reproduces and programmatically verifies every table cell, statistical $z$-score, Clopper--Pearson binomial bound, difference-in-differences interval, and gate-lock SHA-256 checksum directly from primary raw data with zero network calls and zero API credentials. The manuscript, figures, and datasets are released under \textbf{CC-BY-4.0}, while all Python scripts and Lean~4 formalizations are dual-licensed under the \textbf{MIT License} (\code{LICENSE-CODE}). We acknowledge the use of IBM Quantum services for this work; the views expressed are those of the author and do not reflect the official policy or position of IBM or the IBM Quantum team. Portions of the literature triage, Lean proof drafting, circuit-generation scripting, and iterative manuscript-summary review workflow were assisted by automated AI research tooling (archived logs in \code{council/} document AI-assisted reviews of author-supplied summaries rather than independent peer review or independent file execution, and include transient earlier-round AI slips resolved in later rounds); every formal proof in the algebraic core is machine-checked by Lean~4.16.0, every hardware circuit was executed on live IBM Quantum processors, and every reported number was programmatically audited against primary raw count files.

\bibliographystyle{unsrtnat}
\bibliography{references}

\end{document}